\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=31mm,top=28mm,bottom=29mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[final]{microtype}
\usepackage{booktabs,xcolor,fancyhdr}
\usepackage{enumitem}

\usepackage{hyperref}
\definecolor{ink}{HTML}{183E53}
\definecolor{accent}{HTML}{21645E}
\definecolor{muted}{HTML}{526473}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  pdfauthor={Saman Farhat},pdftitle={Serial symmetric exchange in matroids of bounded girth deficit},
  pdfsubject={An asymptotic reduction to basis reversal in bounded rank},
  pdfkeywords={matroid, Gabow conjecture, symmetric exchange, girth, cocircuit},
  bookmarksnumbered=true, pdfdisplaydoctitle=true}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\color{muted}\thepage}
 }
\newtheoremstyle{result}{7pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}
 {\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\setlist[enumerate]{leftmargin=2em,label=\textup{(\roman*)},topsep=4pt,itemsep=2pt,parsep=0pt}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\norm}[1]{\lVert #1\rVert_2}
\newcommand{\dd}{\mathbin{\dot\cup}}
\newcommand{\cut}[1]{M\langle #1\rangle}

\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\textup{DOI}\,\nolinkurl{#1}}}
\newcommand{\refsection}[1]{Section~\ref{#1}}
\newcommand{\thref}[1]{Theorem~\ref{#1}}
\newcommand{\leref}[1]{Lemma~\ref{#1}}
\newcommand{\prref}[1]{Proposition~\ref{#1}}
\allowdisplaybreaks[1]
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Serial symmetric exchange in matroids of bounded girth deficit}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Serial symmetric exchange in matroids of bounded girth deficit},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Serial symmetric exchange in matroids of bounded girth deficit}{Saman Farhat}

\begin{abstract}
Can two disjoint bases of a matroid be exchanged completely, one pair
at a time, using each element once and keeping both sides bases? Fix
\(d\ge1\). In all sufficiently large ranks \(n\), if every circuit has
size at least \(n-d+1\), so that the girth deficit is at most \(d\),
we reduce this question to a single
contraction of rank at most \(d\) on at most \(4d-1\) elements. There
the parts of the two bases need only span, and a step can move a
single element or swap a pair. The proof isolates small cocircuits, the
complements of hyperplanes, and joins two randomly chosen ends of the
sequence around the planned moves. Combined with a construction of Mira, the reduction
shows that the exchange exists for all large ranks in this range if and
only if it exists for every pair of disjoint bases of rank at most \(d\).
Since the exchange is known to exist through rank five, girth at least
\(n-4\) suffices for all sufficiently large \(n\).
\end{abstract}
\section{Definitions and the exchange problem}\label{sec:defs}

Two bases of a matroid can always exchange one element each, and both
remain bases \cite{kotlarziv}. Gabow's conjecture says how far such
exchanges can be chained: for two disjoint bases with \(n\) elements
each, \(n\) exchanges can be arranged so that every element moves
exactly once and the two bases trade places. The conjecture is open.
For large \(n\) and fixed \(d\), when every circuit has at least
\(n-d+1\) elements, a bounded part of the matroid decides the
question: a matroid of rank at most \(d\) on at most \(4d-1\) elements
(\thref{th:small}).

A finite \emph{matroid} \(M\) on a ground set \(E\) specifies which
subsets of \(E\) are independent. The empty set is independent, subsets
of independent sets are independent, and if \(I,J\) are independent with
\(|I|<|J|\), then some element of \(J\setminus I\) can be added to
\(I\) while keeping it independent. The \emph{rank} \(r_M(X)\) of a set
\(X\subseteq E\) is the largest size of an independent subset of \(X\).
We write \(r(M)=r_M(E)=n\). A \emph{basis} is an independent set of
size \(n\), and a set \emph{spans} \(M\) if its rank is \(n\). A
\emph{circuit} is a minimal dependent set. The \emph{girth} \(g(M)\) is
the size of a smallest circuit. On the nonempty unions of disjoint
bases considered below, we call \(n+1-g(M)\) the \emph{girth deficit}.
It is nonnegative, because any \(n+1\) elements are dependent.

\subsection{Two orders}
Write \(E=A\dd B\) for the disjoint union of two bases. Given \(a\in A\)
and \(b\in B\), their \emph{symmetric exchange} is legal if both
\(A-a+b\) and \(B-b+a\) are bases. Here a minus sign deletes a set, a
plus sign takes a union, and a single element stands for its singleton.

A \emph{reversal} of the pair is a choice of orders
\(a_1,\ldots,a_n\) of \(A\) and \(b_1,\ldots,b_n\) of \(B\) for which
\[
  (A-X_i)+Y_i \quad\text{and}\quad (B-Y_i)+X_i
  \quad\text{are bases for every }0\le i\le n,
\]
where \(X_i=\{a_1,\ldots,a_i\}\) and \(Y_i=\{b_1,\ldots,b_i\}\).
Thus each step swaps one pair of previously unused elements, and after
\(n\) steps the pair is \((B,A)\). We also
call this a full serial symmetric exchange. A pair with no reversal is a
\emph{failing pair}. A \emph{state} records the two current sets in
their original order: the set descended from \(A\) comes first. A state
is \emph{feasible} when both sets are bases. In the exchange process we
also call elements \emph{labels}, and \(A\) and \(B\) the two \emph{sides}.

Gabow's conjecture is the assertion that every pair of disjoint bases
has a reversal. Kotlar and Ziv
\cite[Conjectures~1.1 and~1.2]{kotlarziv} state it explicitly,
tracing it to Gabow \cite{gabow}. The disjoint formulation is
convenient. Elements
outside the two bases can be deleted. For bases that intersect, one may
contract their intersection, reverse the remaining elements and keep the
common elements fixed. In our large-rank statements \(n\) always counts
the elements of \emph{one disjoint basis}.

\subsection{Flats and minors}\label{sec:flats}
The \emph{closure} of \(X\subseteq E\) is
\(\cl_M(X)=\{e\in E:r_M(X+e)=r_M(X)\}\).
A \emph{flat} equals its closure. A \emph{hyperplane} is a flat of rank
\(n-1\). Its complement is a \emph{cocircuit}, and the minimum size of a
cocircuit is the \emph{cogirth} \(g^*(M)\). A set spans \(M\) exactly
when it meets every cocircuit, because a set that fails to span lies in
a hyperplane.

The \emph{dual} \(M^*\) has
as bases the complements of the bases of \(M\). Its circuits are the
cocircuits of \(M\), so \(g(M^*)=g^*(M)\). In particular, a state of
complementary sets is feasible in \(M\) precisely when it is feasible
in \(M^*\).

The \emph{restriction} \(M|X\) keeps the independent subsets of \(X\).
The \emph{contraction} \(M/X\) has ground set \(E-X\) and rank function
\(r_{M/X}(Y)=r_M(X+Y)-r_M(X)\). A \emph{minor} is obtained by restriction
and contraction. We use the notation
\begin{equation}\label{eq:contract}
  \cut{S}=M/(E-S).
  \qquad
  W\subseteq S\text{ spans }\cut{S}
  \ \Longleftrightarrow\ (E-S)+W\text{ spans }M .
\end{equation}
For any set \(T\) spanning \(M\), its intersection with \(S\) spans
\(\cut{S}\). Indeed \((E-S)+(T\cap S)\) contains \(T\).

\subsection{The replacement test}\label{sec:test}
We recall why a long circuit gives many choices for an exchange on one
side. We use the usual facts about rank and closure \cite{oxley}.
In particular, rank is submodular, meaning that
\[
  r_M(X+Y)+r_M(X\cap Y)\le r_M(X)+r_M(Y).
\]
Indeed, extend a basis of \(X\cap Y\) first to a basis of \(X\), then
to a basis of \(X+Y\). The elements added in the last extension lie in
\(Y-X\) and together with the original basis form an independent subset
of \(Y\). This gives the inequality. It implies that adding an element
of \(\cl_M(X)\) to any superset of \(X\) leaves its rank unchanged:
apply submodularity to the superset and to \(X+e\).

Let \(I\) be independent, \(y\notin I\), and \(I+y\) dependent. It
contains a circuit, and every circuit in it contains \(y\), because
\(I\) is independent. The circuit is unique. If two distinct circuits
\(K_1,K_2\) occurred, their intersection would be a proper subset of
both and hence independent, and
submodularity would give
\(r_M(K_1+K_2)\le |K_1+K_2|-2\). But \((K_1+K_2)-y\) is a subset of
\(I\), so \(r_M(K_1+K_2)\ge |K_1+K_2|-1\). We call the circuit the
\emph{fundamental circuit} of \(y\) at \(I\).

For a basis \(C\) and \(y\notin C\), deleting \(x\in C\) from \(C+y\)
gives a basis exactly when it destroys this circuit. Equivalently,
\(y\notin\cl_M(C-x)\), where the closure is a hyperplane. If
\(g(M)\ge n-d+1\), the circuit uses at least \(n-d\) members of \(C\).
Thus at most \(d\) choices of \(x\) fail the test for a fixed \(y\).

\subsection{Moving elements in a contraction}\label{sec:moves}
Let \(N\) be a matroid on a partition \(U\dd V\) in which both parts
span \(N\). A \emph{transfer sequence} moves each element exactly once to
the other side. One step can move one unused element alone, or it can
swap an unused element of \(U\) with an unused element of \(V\). Both
sides must span \(N\) after each step. For rank zero the spanning
condition is automatic. If both parts are bases, no element can move
alone, because a basis is a minimal spanning set. A transfer
sequence is then exactly a reversal.

This distinction arises when we watch only some of the labels in an
exchange. For example, take the rank-one matroid on \(\{u,v,w\}\) in
which every singleton is a basis. Starting at \((\{u,v\},\{w\})\), move
\(u\) alone and then swap \(v,w\). Both sides stay nonempty, and the final
state is \((\{w\},\{u,v\})\). In a larger matroid the single move of
\(u\) can be half of a swap with an element outside the displayed set.

\subsection{Conventions}
All asymptotic statements concern \(n\to\infty\) with \(d\) fixed.
Implicit constants, including those written \(O_d\), may depend on
\(d\) and on any other parameter explicitly held fixed. We write
\(f=O(h)\) when \(f/h\) stays bounded
and \(f=o(h)\) when \(f/h\to0\).
All logarithms are natural. We use uniform probability on finite
sets unless we specify a different law. A density relative to that
law is the ratio of point probabilities. We denote expectation, variance
and covariance by \(\E,\Var,\Cov\), respectively. We write
\(\norm{f}=(\E |f|^2)^{1/2}\).

\section{Main results}\label{sec:results}

A large girth gives many ways to insert any one element into a basis:
by the replacement test (\refsection{sec:test}), when \(g(M)\ge n-d+1\)
at most \(d\) choices of the element to be removed fail. It need not
give many ways to remove a particular element. For example, the
complement of a hyperplane can consist of just two elements, \(e\) and
\(e'\). If a basis \(C\) contains \(e\) but not \(e'\), then
\(C-e\) lies in the hyperplane and has rank \(n-1\), so the hyperplane
is its closure, and \(C-e+x\) is a basis only for \(x=e'\).
We isolate such restrictions before choosing the exchange orders.

\begin{theorem}[Bounded contraction]\label{th:small}
Fix an integer \(d\ge1\). For all sufficiently large \(n\), let
\(M\) have rank \(n\), ground set \(E=A\dd B\) with \(A,B\) bases, and
\(g(M)\ge n-d+1\). There is a set \(S_0\subseteq E\) with
\[
  |S_0|\le3d^2,\qquad r(\cut{S_0})\le d
\]
such that \((A,B)\) has a reversal in \(M\) if and only if
\((A\cap S_0,B\cap S_0)\) has a transfer sequence in \(\cut{S_0}\).
Moreover, there is a subset \(T\subseteq S_0\) with \(|T|\le4d-1\)
for which the same equivalence holds with \(T\) in place of \(S_0\).
If \(g^*(M)>3d\), both sets can be empty.
\end{theorem}

The condition on the right is a question about the minor \(\cut T\),
which has at most \(4d-1\) elements and rank at most \(d\): can
\(A\cap T\) and \(B\cap T\) trade all their elements, one at a time
or in pairs, while both sides keep spanning? These sides need not be
bases. The two steps serve different purposes. Small cocircuits determine
\(S_0\), which also has the property in \eqref{eq:small} below, and a
separate argument for spanning parts in any finite matroid reduces the
number of labels. The smaller set \(T\) need not satisfy
\eqref{eq:small}.

In particular, a failing pair gives a minor of rank at most \(d\) with
a failing pair of disjoint bases. Choose a basis in each of the two
spanning parts of \(\cut{S_0}\). They are disjoint and have rank at
most \(d\). If they have a reversal, first reverse them and then move
every remaining element alone. The reversed bases keep both sides
spanning throughout the remaining moves. Thus if the transfer sequence
fails to exist, the two chosen bases fail even after restriction to
their union.

\begin{theorem}[Rank and girth deficit]\label{th:equiv}
For each fixed integer \(d\ge1\) the following statements are equivalent.
\begin{enumerate}
\item Every pair of disjoint bases of rank at most \(d\) has a reversal.
\item There is an \(n_0(d)\) such that, for every \(n\ge n_0(d)\),
every disjoint basis pair of rank \(n\) and girth at least \(n-d+1\)
has a reversal.
\end{enumerate}
In \textup{(ii)} the girth is measured on the union of the two bases.
\end{theorem}

The implication from \textup{(i)} to \textup{(ii)} follows from
\thref{th:small} and the paragraph after it. For the converse we use
Mira's construction
\cite{miraconnect} and count the orders it gives in \refsection{sec:lift}.

\begin{corollary}\label{cor:girth}
For all sufficiently large \(n\), let \(M\) have rank \(n\) and ground
set \(E=A\dd B\) with \(A,B\) bases. The pair \((A,B)\) has a reversal
if
\[
                   g(M)\ge n-4\qquad\text{or}\qquad g^*(M)\ge n-4 .
\]
For each fixed \(d\ge1\), the conditions \(g(M)\ge n-d+1\) and
\(g^*(M)>3d\) together also suffice for all sufficiently large \(n\).
\end{corollary}
\begin{proof}
Garamv\"olgyi, Mizutani, Oki, Schwarcz and Yamaguchi
\cite[Proposition~4.3 and the paragraph following it]{gmosy}
establish the conjecture through rank five as a consequence of their
computer-assisted classification. Hence \textup{(i)} of \thref{th:equiv}
holds with \(d=5\), and every pair \((A,B)\) with \(g(M)\ge n-4\) has a
reversal. It has the same reversal in the dual \(M^*\), by
\refsection{sec:flats}, and \(g(M^*)=g^*(M)\). The second assertion
follows from the empty set case of \thref{th:small}.
\end{proof}

The reduction can be carried out with \(O_d(n^{3d})\) rank queries
(\refsection{sec:middle}). It decides existence; the long orders in
\(M\) come from an existence proof. The same method also lets us
prescribe the last swaps of a reversal (\refsection{sec:end}).

\subsection{Background and proof idea}
Kotlar and Ziv \cite{kotlarziv} proved the full result in rank four.
Garamv\"olgyi, Mizutani, Oki, Schwarcz and Yamaguchi \cite{gmosy}
established it through rank five with a computer-assisted argument.
A manuscript of Mira \cite{mirarank} reports a computer-assisted proof
through rank seven. If one uses that result in \thref{th:equiv}, the
bound in the first part of Corollary~\ref{cor:girth} becomes \(n-6\).
We use only the published rank-five result there.

The conjecture also holds for several classes of matroids. Gabow
\cite{gabow} observed it for transversal matroids. It was proved for
graphic matroids by Kajitani, Ueno and Miyano \cite{kajitani} and by
Cordovil and Moreira \cite{cordovil}, for sparse paving matroids by
Bonin \cite{bonin}, and for split matroids by B\'erczi and Schwarcz
\cite{split}. B\'erczi, M\'atrav\"olgyi and Schwarcz \cite{regular}
proved it for regular matroids, those representable over every field.

The proof of \thref{th:small} builds on a method of Mira
\cite{miradense,miraquarter}. Mira constructs the two ends of an order
by two random walks with uniform marginals. The theorem proved there
concerns two matroids on a common ground set \(A\dd B\), each having
\(A\) and \(B\) as bases: under a bound on the girth deficits,
\(A\) can be changed into \(B\) through common bases, one exchange at a
time. For the pair \(M,M^*\) of a single matroid, \cite{miraquarter}
treats large \(n\) when the girth deficits of \(M\) and \(M^*\) sum to
at most \(n/4\). It allows both deficits to grow. We keep the deficit
of \(M\) bounded and impose no bound on the deficit of \(M^*\). Even
cogirth two is allowed, as in \refsection{sec:lift}, where an example
of girth \(n\) has dual girth deficit \(n-1\). The new difficulty is
that one label can have very few possible partners even at the first
step.

We first prove the assertion about \(S_0\). We enlarge \(S_0\) to a set
\(S\) of size \(o(n)\) so that each cocircuit that leaves \(S\) has many
elements outside it (\refsection{sec:prepare}). We plan the moves of
\(S\) in the middle of the order, leaving the partners of its single
moves unspecified. Next we show that almost every pair of subsets of
the appropriate sizes outside \(S\) can be used, in some order, for the
first part of the reversal (\refsection{sec:outer}). The same holds from
the opposite end. The subsets are chosen by a random walk whose two
marginal orders stay uniform, and successive conditional expectations
bound the dependence between the two sides (\refsection{sec:sampling}).
Finally we choose these subsets disjointly and use a rank count to
fill the gap (\refsection{sec:middle}). Only the
\emph{sets} reached by the walks enter the argument that joins the two
ends, not the order of the labels inside them. Two disjoint
bases in a restriction then let us contract all but \(4d-1\) labels
(\leref{le:linear}).

We start with the short proof of the converse in \thref{th:equiv},
which uses a construction of Mira (\refsection{sec:lift}). The reduction
itself occupies Sections~\ref{sec:prepare}--\ref{sec:middle}.

\section{Passing a failure to higher rank}\label{sec:lift}

Mira \cite[Section ``The unrestricted problem at high girth and connectivity'']{miraconnect}
gives the construction below, together with the two arguments at the
end of the proof: projecting a reversal onto the old labels, and
lifting a reversal in the other direction. We give two descriptions of
the rank function and record the exact number of lifts.

\begin{proposition}\label{pr:lift}
Let \(N\) be a matroid of rank \(j\ge1\) whose ground set is the union
of two disjoint bases \(A',B'\). For each \(n\ge j\) there is a matroid
\(M\) of rank \(n\) on two disjoint bases \(A,B\) with \(A\supseteq A'\)
and \(B\supseteq B'\), and \(g(M)\ge n-j+1\). If the pair \((A',B')\)
has \(R\) reversals, counted as pairs of orders, then the pair \((A,B)\)
has
\[
                  R\binom{n}{j}\bigl((n-j)!\bigr)^2
\]
reversals.
\end{proposition}

\begin{proof}
Write \(T=A'\dd B'\) and \(m=n-j\). Add disjoint sets \(U,V\) of
\(m\) new labels each, put \(F=U\dd V\) and \(E=T\dd F\), and let
\(A=A'\cup U\) and \(B=B'\cup V\). Following Mira, let \(Q\) be the
truncation to rank \(n\) of the direct sum of \(N^*\) on \(T\) and the
free matroid on \(F\), and let \(M=Q^*\). In the direct sum the ranks
add and every subset of \(F\) is independent. Truncation keeps the
independent sets of size at most \(n\). Thus the matroid \(Q\) before
dualizing has
\[
             r_Q(X)=\min\{n,r_{N^*}(X\cap T)+|X\cap F|\}.
\]
For \(M=Q^*\) we use \(r_M(X)=|X|+r_Q(E-X)-n\). Indeed, extend a
largest independent subset \(I\) of \(E-X\) to a basis of \(Q\). The
complement of this basis meets \(X\) in a basis of \(M|X\), of size
\(|X|-(n-|I|)\). The same argument applied to \(N\) gives
\(r_{N^*}(T-X)=j-|X\cap T|+r_N(X\cap T)\), since \(|T|=2j\). Hence
\begin{equation}\label{eq:lift-rank}
 r_M(X)=|X|+r_Q(E-X)-n=\min\{|X|,m+r_N(X\cap T)\}.
\end{equation}
Equivalently \(I\) is independent exactly when
\(|I|-r_N(I\cap T)\le m\). This also covers \(m=0\).
The rank is \(n\), both \(A\) and \(B\) are bases, and every set of
size at most \(m\) is independent. In particular \(g(M)\ge m+1=n-j+1\).

By \eqref{eq:lift-rank}, an \(n\)-set is a basis exactly when its
intersection with \(T\) spans \(N\). At a feasible state each side
contains at least \(j\) old labels. There are only \(2j\) in all, so
each side contains exactly \(j\), and the two intersections with \(T\)
are bases of \(N\). No legal step can swap an old label for a new one,
since one side would be left with \(j-1\) old labels.

Deleting the steps on \(U,V\) from a reversal therefore leaves a
reversal of \((A',B')\). After each remaining step, both sides still
contain a basis of \(N\). Conversely, choose any \(j\) of the \(n\)
positions for the steps of a reversal of \((A',B')\), and fill the
other positions with arbitrary orders of \(U\) and \(V\). Every state
is feasible, because the old part of each side is a basis of \(N\).
A reversal of \((A,B)\) determines the old reversal, the \(j\)
positions and both new orders. This gives exactly \(\binom nj(m!)^2\) reversals for each old
reversal.
\end{proof}

\begin{example}
Take \(j=2\), let every pair of old labels be a basis, and take
\(n=4\). Each of the two orders of \(A'\) combines with each of the two
orders of \(B'\), so \(R=4\), and the construction gives
\(4\binom42(2!)^2=96\) reversals. For an example with few choices,
take \(j=1\) and \(n\ge2\). The \(2n-2\) new labels form a
hyperplane, so the two old labels must be exchanged with each other.
The girth is \(n\): every \(n-1\) labels are independent, while any
\(n\) new labels are dependent. The cogirth is two, because the two
old labels are the complement of that hyperplane.
\end{example}

If \thref{th:equiv}\textup{(i)} fails for some \(j\le d\), some pair
of disjoint bases of rank \(j\ge1\) has no reversal. The construction
then gives, for every \(n\ge j\), a failing pair of rank \(n\) and
girth at least \(n-j+1\ge n-d+1\). No threshold \(n_0(d)\) then
satisfies \textup{(ii)}. This proves the converse in \thref{th:equiv}.

\section{Setting aside the elements in small cocircuits}\label{sec:prepare}

We now assume \(g(M)\ge n-d+1\). Then every set of size \(n-d\) is
independent. In particular, a set obtained from \(E\) by removing
\(o(n)\) elements still has rank at least \(n-d\).

\subsection{Two choices of scale}
We begin with a rank count that will be used twice. Let \(S\subseteq E\),
and let \(D\) be a cocircuit with \(D-S\ne\varnothing\). Then adjoining
\(D\) to \(S\) lowers the rank of \(E-S\) by at least one. Indeed,
\(E-S\) meets \(D\), so its closure is a flat not contained in the
hyperplane \(E-D\). The intersection of the two is a proper subflat of
the closure, and \(E-S-D\) lies in it.

The set \(S_0\) in \thref{th:small} is obtained as follows. Start with
the empty set and adjoin a cocircuit whenever it has between one and
\(3d\) elements outside the current set. Stop when no such cocircuit
remains. There are at most \(d\) additions. Otherwise, after \(d+1\)
of them the complement has rank at most \(n-d-1\). But for large \(n\)
it still has at least \(n-d\) elements, hence rank at least \(n-d\), a
contradiction. Since \(r(\cut{S_0})=n-r_M(E-S_0)\), we conclude
\begin{equation}\label{eq:small}
 |S_0|\le3d^2,\quad r(\cut{S_0})\le d,\qquad
 D\subseteq S_0\ \text{or}\ |D-S_0|>3d
 \quad\text{for every cocircuit }D .
\end{equation}
If \(g^*(M)>3d\), the procedure stops at once.

For the sampling argument we use a larger set with a stronger
property. Later the starting set \(T\) below will be \(S_0\) or a set
whose elements we want to keep fixed.

\begin{lemma}\label{le:enlarge}
Let \(T\subseteq E\) have size bounded independently of \(n\). Put
\(q=\lceil n^{2/3}\rceil\) and \(t=\lceil(\log n)^2\rceil\). There are
a set \(S\supseteq T\) and a number \(L\) such that
\begin{align}
 &r(\cut{S})\le d,\qquad qt\le L\le qt^{d+1}=o(n),
                 \qquad |S|=O_d(L/t),\label{eq:scales}\\
 &D\subseteq S\quad\text{or}\quad |D-S|>L
                       \quad\text{for every cocircuit }D . \label{eq:escape}
\end{align}
In particular \((q+|S|)\log n=o(L)\).
\end{lemma}

\begin{proof}
Set \(S=T\) and \(i=0\), and let \(L_i=qt^{i+1}\). If some cocircuit
\(D\) satisfies \(1\le|D-S|\le L_i\), adjoin it to \(S\), increase
\(i\) by one and repeat. If there is none, stop and take \(L=L_i\).

Even \(d+1\) additions would use at most
\(|T|+\sum_{i=0}^d L_i=o(n)\) elements. The complement would then
still have rank at least \(n-d\), whereas each addition lowers its
rank by at least one, starting from \(n\). Hence there are at most \(d\)
additions, and \(i\le d\) at termination. Now
\(qt\le L=L_i\le qt^{d+1}=o(n)\), and the complement still has rank
at least \(n-d\), so \(r(\cut S)\le d\). At termination no cocircuit
has between one and \(L_i\) elements outside \(S\), which is
\eqref{eq:escape}. Finally
\[
 |S|\le |T|+\sum_{h=0}^{i-1}L_h\le |T|+\frac{L_i}{t-1}=O_d(L/t).
\]
For the last assertion, \(q\log n/L\le(\log n)/t\) and
\(|S|\log n/L=O_d((\log n)/t)\), and both tend to zero.
\end{proof}

Write \(E_o=E-S\), \(A_o=A\cap E_o\), \(B_o=B\cap E_o\), and
\(N=\cut S\). We call the elements of \(E_o\) ordinary. We will use the
following consequence of \eqref{eq:escape} often. If \(W\subseteq S\)
spans \(N\) and a hyperplane \(H\) of \(M\) contains \(W\), then
\begin{equation}\label{eq:outside}
                              |E_o-H|>L .
\end{equation}
Indeed, if \(E_o\subseteq H\), then \(E_o+W\) would fail to span \(M\),
contrary to \eqref{eq:contract}. The cocircuit \(E-H\) therefore meets
\(E_o\), and \eqref{eq:escape} applies to it.

The gap between \(|S|\) and \(L\) is used twice. In
\refsection{sec:outer} we count the hyperplanes that contain all but
at most \(q+d+|S|\) elements of one basis. The logarithm of their
number is \(o(L)\), while the probability bound for each hyperplane
decreases exponentially in \(L\). In \refsection{sec:middle} we check
at most \(|S|+1\) successive states, with a failure probability of at
most \(8d/L\) at each state.

\subsection{Planning the moves on the selected set}
For use in the last section we allow equally many elements on the two
sides to stay fixed. Choose \(F_A\subseteq A\) and \(F_B\subseteq B\)
with \(|F_A|=|F_B|=s\), where \(s\) is fixed, and write
\(F=F_A\dd F_B\). The target is
\begin{equation}\label{eq:target}
       A^\circ=F_A+(B-F_B),\qquad B^\circ=F_B+(A-F_A).
\end{equation}
We assume that the target sets are bases. In the main theorem \(s=0\).
A \emph{plan on \(S\)} is a transfer sequence for the two sets
\(A\cap S\) and \(B\cap S\) in \(N\), with the sole change that the
elements of \(F\subseteq S\) stay where they are. Thus each element of
\(S-F\) moves once, and the intersections of the two sides with \(S\)
span \(N\) throughout. We use the same convention for a plan on
\(T\subseteq S\) in \(\cut T\) when \(F\subseteq T\).

\begin{lemma}\label{le:spares}
Let \(F\subseteq T\subseteq E\), let the target sets in \eqref{eq:target}
be bases, and let \(S\) be the set obtained from
\(T\) by \leref{le:enlarge}. Suppose a plan on \(T\) is given. If
every cocircuit \(D\) with \(D-T\ne\varnothing\) satisfies
\(|D-T|>5d\), then the plan extends to a plan on \(S\): the
restriction to \(T\) of some plan on \(S\) is the given plan. For
\(s=0\) the bound \(|D-T|>3d\) suffices.
\end{lemma}

\begin{proof}
Put \(U=S-T\) and \(P=N|U\), so that \(N/U=\cut T\). Call the sides
that contain \(A\cap S\) and \(B\cap S\) the first and the second.

We first show that every cocircuit of \(P\) is \(D-T\) for some
cocircuit \(D\) of \(M\) with \(D\subseteq S\). Let \(H_P\) be a
hyperplane of \(P\). Add a point of \(U-H_P\) to a basis of \(H_P\),
and extend to a basis of \(N\). Deleting the added point from this
basis and taking the closure in \(N\) gives a hyperplane \(H_N\) of
\(N\). It contains \(H_P\) and misses the added point, so \(H_N\cap U\)
is a proper flat of \(P\) containing the hyperplane \(H_P\), that is,
\(H_N\cap U=H_P\). Now \(H=\cl_M(H_N\cup E_o)\) is a hyperplane of \(M\).
By the contraction rank formula, its rank is
\(r_M(E_o)+r_N(H_N)=n-1\), and it meets \(U\) in \(H_N\cap U=H_P\). Its
complement \(D\) lies in \(S\), and \(D-T=U-H_P\) is the cocircuit of
\(P\).

Consequently, deleting at most \(5d\) elements of \(U\) leaves a
spanning set of \(P\). Otherwise the remaining set lies in a
hyperplane of \(P\) and misses the corresponding cocircuit \(D-T\),
which is nonempty and has at most \(5d\) elements. For \(s=0\) we use
the same statement with \(3d\).

Choose a basis of \(N\) inside each of \(A\cap S,B\cap S,A^\circ\cap S\)
and \(B^\circ\cap S\). They exist by \eqref{eq:contract}, and their
union has size at most \(4d\). If \(s=0\), then \(A^\circ=B\) and
\(B^\circ=A\), so the last two can repeat the first two in opposite
order, and the union has size at most \(2d\). Choose two disjoint
bases \(Z_1,Z_2\) of \(P\) avoiding this union. After deleting from
\(U\) the at most \(4d\) elements of the union, a spanning set
remains, and it contains \(Z_1\). For \(Z_2\) we must avoid at most
\(d\) more elements, so the deletion bound applies again. Rank zero
simply gives two empty sets.

Now put all of \(Z_1\) on the first side and all of \(Z_2\) on the
second, using single moves only for labels that start on the other
side. The two chosen initial bases of \(N\) stay in place. Next carry
out the plan on \(T\), and move each element of \(U-(Z_1+Z_2)\) alone
to the other side. During this part, each side contains a basis of \(P\) and a
spanning set of \(N/U\). Their union spans \(N\) by the contraction
rank formula: for \(X\subseteq S\),
\(r_N(X)\ge r_P(X\cap U)+r_{N/U}(X\cap T)\).

At this point both chosen target bases of \(N\) are in place, since
they avoid \(Z_1+Z_2\). Move exactly the members of \(Z_1+Z_2\) that
have not yet moved. The target bases remain in place. In particular a
label moved in the first stage is already on its target side and stays
there. Each member of \(S-F\) moves once.
\end{proof}

\subsection{What remains to prove}
\begin{proposition}[Realizing a plan]\label{pr:realize}
Suppose \(S\supseteq F\) satisfies \eqref{eq:scales} and
\eqref{eq:escape}, and the sets in \eqref{eq:target} are bases.
For sufficiently large \(n\), any plan on \(S\) can be realized by
legal symmetric exchanges in \(M\) from \((A,B)\) to
\((A^\circ,B^\circ)\). Each
element outside \(F\) moves once. Keeping just the moves on \(S\)
recovers the plan.
\end{proposition}

We prove the proposition in Sections~\ref{sec:sampling}--\ref{sec:middle}.
It is useful first to count the positions. Write \(a=|A\cap S|\) and
\(b=|B\cap S|\). Each of the \(a-s\) elements of \(A\cap S\) outside
\(F_A\) either takes part in a swap inside \(S\) or moves alone. If
the plan uses \(c\) swaps inside \(S\), it therefore has \(a-s-c\)
single moves from \(A\) and \(b-s-c\) from \(B\). Each
single move needs an ordinary partner from the other side. Thus the
middle part of the order has length \(h\), and the remaining steps
exchange ordinary pairs, \(\ell\) at the beginning and \(\ell'\) at the
end:
\begin{equation}\label{eq:lengths}
 h=a+b-2s-c,\qquad
 \ell=\left\lfloor\frac{n-s-h}{2}\right\rfloor,\qquad
 \ell'=n-s-h-\ell .
\end{equation}
In particular \(h=o(L)\), while \(\ell,\ell'=n/2+o(n)\). After reserving
\(\ell+\ell'\) elements in each ordinary group for the two ends, exactly
\(b-s-c\) elements of \(A_o\) and \(a-s-c\) elements of \(B_o\)
remain for the middle, as required.

\begin{example}\label{ex:positions}
Consider the rank-one example in \refsection{sec:moves} with
\(S=\{u,v,w\}\), \(A\cap S=\{u,v\}\) and \(B\cap S=\{w\}\).
To illustrate the counts, take \(n=10\) and \(s=0\). The plan moves
\(u\) alone, then swaps \(v\) and \(w\). Thus \(a=2\), \(b=1\),
\(c=1\), \(h=2\) and \(\ell=\ell'=4\). The eight ordinary labels of \(A\)
all occur in the two ends. Of the nine ordinary labels of \(B\), one
is needed in the middle. Call it \(z\). The last two columns give
the intersections after each group of swaps.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Positions & Pairs exchanged & First side in \(S\)
                                  & Second side in \(S\)\\
\midrule
\(1\)--\(4\) & Ordinary pairs & \(\{u,v\}\) & \(\{w\}\)\\
\(5\) & \(u,z\) & \(\{v\}\) & \(\{u,w\}\)\\
\(6\) & \(v,w\) & \(\{w\}\) & \(\{u,v\}\)\\
\(7\)--\(10\) & Ordinary pairs & \(\{w\}\) & \(\{u,v\}\)\\
\bottomrule
\end{tabular}
\end{center}
\end{example}

\section{Choosing two subsets without replacement}\label{sec:sampling}

Following Mira \cite{miradense,miraquarter}, we use a walk that chooses an unused label
on each side at every step. We need each of the two orders to be
uniform. We also need the two \emph{unordered} endpoint sets to be
nearly independent and uniform. The first property follows from a choice of
transition probabilities. For the second we give a direct estimate by
successive conditional
expectations. It applies to two sets of different sizes and does not
require a uniform upper bound on the fraction of missing cells in each row.

\subsection{A distribution supported on the allowed pairs}
A bipartite graph on two sets of sizes \(p,u\) is a set of allowed
pairs, called edges. The degree of a vertex is the number of partners
it has. View the pairs as cells in an array of \(p\) rows and \(u\)
columns. We seek a nonnegative array \(w\) with row means and column
means one. Then the probability assigned to cell \((i,j)\) is
\(w_{ij}/(pu)\). Its marginals on the rows and on the columns are
both uniform.

\begin{lemma}\label{le:rectangle}
Suppose \(n/3\le p,u\le n\), the number \(f\) of missing edges is
at most \(d(p+u)\), and every degree is at least \(q=\lceil n^{2/3}\rceil\).
For sufficiently large \(n\) there is such an array vanishing off the
edges and satisfying
\[
                        \E (w-1)^2=O_d(1/q),
\]
where the expectation is for a uniformly chosen cell.
\end{lemma}

\begin{proof}
Start with weight one at each cell, and process the missing pairs one
at a time. For a missing pair \((i,j)\), let \(R_j\) be the rows
joined to \(j\) and \(C_i\) the columns joined to \(i\). Use all
allowed cells \((k,l)\) in \(R_j\times C_i\). Their number \(m_{ij}\)
satisfies
\[
 m_{ij}\ge |R_j||C_i|-f\ge\tfrac12 |R_j||C_i|,
\]
because \(|R_j|,|C_i|\ge q\) and \(f=O_d(n)=o(q^2)\). For each such
cell subtract \(1/m_{ij}\) at \((i,j)\) and \((k,l)\), and add
\(1/m_{ij}\) at \((i,l)\) and \((k,j)\). Each of these four changes
preserves all row and column sums. The three cells other than
\((i,j)\) are allowed, so the only missing cell touched is
\((i,j)\), which ends with weight zero.

Each allowed cell loses at most \(2f/q^2=o(1)\) in total. It can play
the role of \((k,l)\) for at most \(f\) missing pairs, and each time
it loses at most \(2/q^2\). For a fixed missing cell, the gain at any
one allowed cell is at most \(2/q\), by summing over the possible
fourth corner: in row \(i\) the gain is at most \(|R_j|/m_{ij}\le2/|C_i|\),
and in column \(j\) at most \(2/|R_j|\). Gains can come only from the
same row or column. Thus the array is nonnegative, and
\[
 \max_{i,j}|w_{ij}-1|\le 1+2(p+u)/q,\qquad
 \E|w-1|\le 4f/(pu).
\]
Here the missing cells contribute \(f\) to the sum of \(|w_{ij}-1|\),
and the allowed cells lose \(f\) and gain \(2f\) in total. The product
of these bounds proves the assertion.
\end{proof}

\subsection{The distribution at a given step}
Consider two finite sets and take \(m\) successive pairs of labels
without
replacement, with \(1\le m\) at most the size of either set. Each
pair has one label from each set. At each step the transition
may depend on the two sets already picked. Histories with the same two
sets must use the same transition. We describe the transition at step
\(i\) by its density \(w_i\), taken relative to two independent uniform
choices from the remaining labels. The reference law throughout this
subsection uses two independent uniform orders. The walk uses the
transitions \(w_i\). For each \(k\), let \(g_k\)
denote the density of the two unordered sets after \(k\) steps of the walk
relative to the reference law for the first \(k\) labels of each
order. Put \(g_0=1\).

\begin{lemma}[Endpoint estimate]\label{le:walk}
Suppose that at every state the row and column means of \(w_i\) are
one, and that \(\E (w_i-1)^2\le\varepsilon\) for the uniform choice of
a cell at that state. Then each individual order is uniform. If
\(H_m=\sum_{i=1}^m 1/i\) and \(\rho=\sqrt{\varepsilon H_m}<1\), then
\[
            \max_{0\le k\le m}\norm{g_k-1}
                       \le \frac{\rho}{1-\rho}.
\]
\end{lemma}

\begin{proof}
The row and column means of \(w_i\) are one. Hence, conditional on the
labels picked so far, the next label is uniform on each side. A
one-sided order of length \(m\) is then uniform among ordered samples
of \(m\) distinct labels.

For the joint law, work on the reference space of the two independent
orders. Fix \(1\le k\le m\) and a real function \(f\) of the two unordered
\(k\)-sets with \(\norm f=1\).

Write \(P_i\) for the conditional expectation that reveals the first
\(i\) entries of the first order and the entire second order. Define
\(Q_j\) with the two orders interchanged. These averaging operators
commute by independence. Their successive differences give the mixed
increments
\[
       D_{ij}f=(P_i-P_{i-1})(Q_j-Q_{j-1})f,\qquad 1\le i,j\le k .
\]
They are mutually orthogonal in the inner product \(\E[uv]\).
Indeed, let two increments have first indices \(i<i'\). Since the
operators commute, their product equals \((P_i-P_{i-1})\) applied to a
function that does not depend on the \(i\)-th entry of the first
order. The mean of such a function is zero. The same argument applies
when the second indices differ. The differences in each coordinate, together with its initial
mean, decompose \(f\) into orthogonal terms. Thus
\(\sum_{i,j}\norm{D_{ij}f}^2\le1\).

\smallskip
\noindent\emph{A bound on the diagonal.}
For each \(i\), the numbers \(\norm{D_{ij}f}^2\) are nondecreasing in
\(j\). Let \(j<k\). The function \(h=(P_i-P_{i-1})f\) depends on the
second order only through its unordered \(k\)-set. Fix the entire
first order and the first \(j-1\) entries of the second order. Let
\(X,Y\) be the next two draws and let \(G(X,Y)\) be the conditional
mean of \(h\) after the two draws. It is symmetric in \(X,Y\), since
\(h\) ignores the order inside the \(k\)-set. Write \(R(X)=\E[G\mid X]\),
so that \(\E[G\mid Y]=R(Y)\). In this paragraph all moments are
conditional on the fixed information.

Conditional on \(X\) alone, the mean of \(h\) is \(R(X)\); after both
draws it is \(G(X,Y)\). Thus the \(j\)-th increment \((Q_j-Q_{j-1})h\)
has mean square \(\Var(R(X))\), and the next has mean square
\(\Var(G)-\Var(R(X))\).
If there are \(v\) labels left before the two draws, averaging over
the \(v-1\) possibilities for \(Y\) after observing \(X\) gives
\[
    \Cov(R(X),R(Y))=-\frac{\Var(R(X))}{v-1}.
\]
Consequently
\[
 \Var(R(X)+R(Y))\le 2\Var(R(X)),\qquad
 \Cov(G,R(X)+R(Y))=2\Var(R(X)).
\]
If \(\Var(R(X))=0\) the desired comparison is immediate. Otherwise
Cauchy--Schwarz gives \(\Var(G)\ge2\Var(R(X))\), so the next mean
square is at least the previous one. Averaging over the fixed
information proves monotonicity.

Monotonicity and then Cauchy--Schwarz with weights \(k-i+1\) give
\begin{equation}\label{eq:diag}
 \sum_{i=1}^k (k-i+1)\norm{D_{ii}f}^2
       \le \sum_{1\le i\le j\le k}\norm{D_{ij}f}^2\le 1,\qquad
 \sum_{i=1}^k\norm{D_{ii}f}\le\sqrt{H_k}.
\end{equation}

\smallskip
\noindent\emph{Changing one transition at a time.}
For \(0\le i\le k\), consider the law that uses the walk for \(i\)
steps and independent uniform choices afterwards. The difference
between the expectations of \(f\) under the laws for \(i\) and
\(i-1\) steps of the walk is
\[
             \E\bigl[g_{i-1}(w_i-1)P_iQ_i f\bigr].
\]
Here \(g_{i-1}\) is evaluated at the two prefix sets. This suffices
because \(w_i\) depends only on these sets and the two next labels,
and the conditional mean of \(f\) is unchanged by reordering the
earlier draws. In this expression we can replace \(P_iQ_i f\) by
\(D_{ii}f\). The other three terms in the expansion omit at least
one new label, and averaging \(w_i-1\) over that label gives zero.
Summing the differences gives
\[
              \E[(g_k-1)f]=
                 \sum_{i=1}^k \E[g_{i-1}(w_i-1)D_{ii}f].
\]
Conditioning on the prefix sets shows that
\(\norm{g_{i-1}(w_i-1)}\le\sqrt{\varepsilon}\norm{g_{i-1}}\).
Use \eqref{eq:diag}, apply Cauchy--Schwarz to each summand, and take
the supremum over \(f\). We obtain
\[
  \norm{g_k-1}\le\sqrt{\varepsilon H_k}\max_{0\le i<k}\norm{g_i}.
\]
If \(D=\max_{0\le k\le m}\norm{g_k-1}\), this says
\(D\le\rho(1+D)\), as required.
\end{proof}

For any event determined by the two endpoint sets the difference between
its probabilities under the two laws is at most \(\norm{g_k-1}\), by
Cauchy--Schwarz applied to its indicator. In our application
\(\varepsilon=O_d(1/q)\) and \(m\le n\), so this difference is \(o(1)\).

\section{Reaching the two ends of the order}\label{sec:outer}

Keep \(S,E_o,A_o,B_o,N\) and the target from \refsection{sec:prepare}.
The two end constructions use only ordinary elements. At the initial
state, the first side holds \(A_o\) and the second side \(B_o\). At
the target, the first side \(A^\circ\) holds \(B_o\) and the second
side holds \(A_o\). From the target we therefore interchange the names
of the sides, and the same convention holds. In either case the current parts
of \(S\) span \(N\) and stay fixed during the walk.

\begin{lemma}\label{le:reach}
From either end, take \(m=\ell\) or \(m=\ell'\) as in \eqref{eq:lengths}.
Choose independently a uniform \(m\)-subset of \(A_o\) and a uniform
\(m\)-subset of \(B_o\). With probability \(1-o(1)\) there are orders of
the two chosen sets that give \(m\) consecutive legal exchanges from
that end.
\end{lemma}

\begin{proof}
Consider a feasible state \((C,D)\). Take as rows and columns the
unused members of \(A_o,B_o\) respectively, and join \(x\) to \(y\)
when the swap is legal. While we construct these \(m\) steps the two
numbers \(p,u\) of available labels are at least \(n/3\), by
\eqref{eq:scales} and \eqref{eq:lengths}. For fixed \(y\), at most
\(d\) rows fail the test that \(C-x+y\) be a basis
(\refsection{sec:test}). For fixed \(x\), at most \(d\) columns fail
the test for \(D-y+x\). Thus at most \(d(p+u)\) pairs are missing.

Whenever the state is feasible and all degrees are at least \(q\), use
the transition of \leref{le:rectangle}. Otherwise record a failure and
use a uniform pair of unused labels. Continue for all \(m\) steps, using
the same rule at each state even after a failure. The rule depends only
on the two sets already selected. \leref{le:walk} therefore applies to
this entire experiment, with \(\varepsilon=O_d(1/q)\). In particular, both
marginal orders are uniform.

\smallskip
\noindent\emph{Bounding the probability of failure.}
The first failure must occur at a feasible state with a vertex of degree
less than \(q\), since all earlier steps were legal. Suppose this vertex
is an unused \(x\in A_o\) and put \(H=\cl_M(C-x)\), a hyperplane.
Every already used
member of \(B_o\) has moved to the first side. It differs from \(x\),
so it lies in \(C-x\) and hence in \(H\). Thus every member of \(B_o-H\)
is still unused and passes the test on the first side. At most \(d\)
of them fail on the other side. Since fewer than \(q\) swaps with \(x\)
are legal,
\begin{equation}\label{eq:few}
 |B_o-H|<q+d,\qquad |B-H|\le u_0,\qquad u_0=q+d+|S|.
\end{equation}
The set \(C\cap S\) spans \(N\) and lies in \(H\).
By \eqref{eq:outside}, \(|A_o-H|>L-q-d>L/2\) for large \(n\).

We count the possible hyperplanes using the original basis \(B\).
If \(|B-H|=v\), then the \(n-v\) elements of \(B\cap H\) are
independent. They extend to a basis of \(H\) using \(v-1\) elements
of \(A\). That basis determines \(H\) by closure. Hence the number of
hyperplanes in \eqref{eq:few} is at most
\begin{equation}\label{eq:howmany}
 \sum_{v=1}^{u_0}\binom nv\binom n{v-1}
       \le \exp\bigl(O(u_0\log n)\bigr)=\exp(o(L)).
\end{equation}

At the failure all unused members of \(A_o\), with the possible exception
of \(x\), belong to \(H\), because they lie in \(C-x\). The unused set
only shrinks. Thus at the \emph{end} of the experiment it still
contains at most one member of \(A_o-H\). We now forget the
time and history of failure. Under the unconditional law this final
unused set is uniform and has size at least \(n/3\): it is \(A_o\)
minus the \(m\) labels drawn from \(A_o\). For a fixed \(H\) with
\(z=|A_o-H|>L/2\), the probability
of meeting \(A_o-H\) in at most one label is bounded by
\[
                        z(2/3)^{z-1}.
\]
Indeed, choose the one label that is allowed to occur. A uniform set
of this size avoids each specified set of \(z-1\) labels with probability
at most \((2/3)^{z-1}\), by the ratio of the two binomial coefficients.
The union bound with \eqref{eq:howmany} gives \(o(1)\). A column of small
degree is treated by exchanging \(A_o,B_o\), \(A,B\), and \(C,D\)
in the same argument. This bound covers all times in the walk.

\smallskip
\noindent\emph{Passing to uniform sets.}
If the endpoint sets admit no legal ordering, the experiment must have
recorded a failure. Hence this event has probability \(o(1)\) under the
walk. The last observation in \refsection{sec:sampling} transfers the
same bound to independent uniform endpoint sets.
\end{proof}

\section{Completing the middle exchanges}\label{sec:middle}

For the middle of the order we only test whether individual sets are
bases. The following count compares, at a fixed time of the plan,
different choices of the two subsets. Its swaps exchange two ordinary
labels of the same original group.

\begin{lemma}\label{le:middle}
Fix \(W\subseteq S\) spanning \(N=\cut S\). Form an \(n\)-set \(C\) by
adjoining to \(W\) one subset of \(A_o\) and one of \(B_o\). Choose
them independently and uniformly with prescribed sizes, both at least
\(n/3\). Then, for sufficiently large \(n\),
\[
                         \Prob(C\text{ is dependent})\le 4d/L.
\]
\end{lemma}

\begin{proof}
All samples have the same probability. Direct an edge from a sample
\(C\) to a sample \(C'=C-x+y\) when \(x,y\) are ordinary elements of
the same group and \(r_M(C')=r_M(C)+1\). We bound the number of edges
leaving the dependent samples and the number entering any sample.

Let \(C\) be dependent, and choose a hyperplane containing \(C\). It
contains \(W\), so by \eqref{eq:outside} more than \(L\) ordinary
elements \(y\) lie outside it. All these elements lie outside
\(\cl_M(C)\). Choose a circuit \(K\subseteq C\). It has at least
\(n-d+1\) elements, so at most \(d-1\) elements of \(C\) lie outside
\(K\), and \(K\) has at least \(n/3-(d-1)\ge n/4\) elements in each
ordinary group. For each \(y\) we can therefore choose \(x\in K\) from
the same group in at least \(n/4\) ways. Deleting \(x\) preserves the
rank of \(C\), and adding \(y\) increases it by one. Thus the outdegree
of \(C\) is at least \(nL/4\).

To count the edges into \(C'\), consider an edge \(C=C'-y+x\), so that
\(r_M(C'-y+x)=r_M(C')-1\). Deleting \(y\) must lower the rank of
\(C'\). Otherwise \(x\notin\cl_M(C'-y)\), and \(C'-y+x\) has rank
\(r_M(C')+1\). Thus every basis of \(M|C'\) contains \(y\), and
\(I-y\) spans \(C'-y\) for a basis \(I\) of \(M|C'\). Moreover
\(x\in\cl_M(C'-y)=\cl_M(I-y)\). In particular \(I+x\) has a unique
circuit, and this circuit omits \(y\). The circuit depends only on
\(I,x\). It uses at least \(n-d\) members of \(I\), so there are at
most \(|I|-(n-d)\le d\) possible \(y\). If \(I+x\) is independent
there are none. With \(n\) possible \(x\in E-C'\), this proves the
indegree bound \(nd\).

Counting the directed edges by their two ends gives the required
fraction \(nd/(nL/4)\).
\end{proof}

\begin{proof}[Proof of \prref{pr:realize}]
Fix the plan before sampling. Take independent uniform orders of
\(A_o,B_o\). In each order allocate the first \(\ell\) labels to the
forward part and the last \(\ell'\) to the backward part. The remaining
labels, in their sampled order within each group, supply the partners
for the single moves of the plan. Equation~\eqref{eq:lengths} shows that
the counts agree: exactly \(b-s-c\) labels of \(A_o\) and \(a-s-c\)
labels of \(B_o\) remain.

By \leref{le:reach}, with probability \(1-o(1)\) the first sets admit
legal orders from the initial state. The same holds for the last sets
from the target. For each end, the two sets have the required independent
uniform distribution. The events for the two ends need not be independent.

Consider any fixed time in the middle part, including its two boundaries.
The intersection of either side with \(S\) is fixed by the plan and
spans \(N\). The ordinary part on that side occupies fixed positions in
the two random orders: one whole outer part, and some partner
positions. The outer part is present in full, because that end has
been exchanged completely or not at all. Hence the ordinary part is a
pair of independent uniform subsets of the prescribed sizes, one from
each group. Each group contributes at least \(\min(\ell,\ell')\ge n/3\)
labels to each side.
By \leref{le:middle} and a union bound, the probability of a dependent
set on either side at any middle time is at most
\[
                      \frac{8d(h+1)}{L}=o(1).
\]
There are \(h+1\) middle times and two sides. Here we used
\(h\le |S|=O_d(L/t)\) and \(t\to\infty\).

With positive probability all three parts succeed. Now order the first
sets in any successful way from the initial state. Do the same for the
last sets starting at the target. Reordering these sets leaves the two
middle boundary states unchanged, since those states depend only on the
sets. Each step of the middle part is a
single swap and all its states are feasible. Finish by reading the
backward part in reverse. The allocations are disjoint, so the resulting
sequence uses every label of \(E-F\) exactly once.
\end{proof}

\subsection{A smaller test for two spanning parts}

The next lemma concerns a finite matroid of any rank. The two parts
may have different sizes. As in the proof of \leref{le:spares}, we
keep one basis in each part to protect the
start and the end, and two further disjoint bases protect the middle.

\begin{lemma}\label{le:linear}
Let \(K\) have rank \(r\ge1\) on \(D=A_0\dd B_0\), with both parts
spanning. There is a set \(T\subseteq D\) of size at most \(4r-1\)
with the following property. The partition admits a transfer sequence
in \(K\) if and only if its intersections with \(T\) admit one in
\(K/(D-T)\). Moreover, every such sequence on \(T\) lifts to one on
\(D\), with its moves in order. In rank zero one may take
\(T=\varnothing\).
\end{lemma}

\begin{proof}
Choose bases \(W_A\subseteq A_0\), \(W_B\subseteq B_0\) of \(K\).
Put \(W=W_A\dd W_B\) and \(V=D-W\). We seek a subset \(U\subseteq V\)
whose restriction has two disjoint bases, leaving few elements of
\(V\) outside \(U\).

Take an inclusion-maximal maximizer \(U\subseteq V\) of
\(\phi(X)=|X|-2r_K(X)\). By the matroid union theorem
\cite{edmonds}, the maximum total size of two disjoint independent
subsets of \(U\) is
\[
  \min_{X\subseteq U}\bigl(|U-X|+2r_K(X)\bigr)
      = |U|-\phi(U) = 2r_K(U).
\]
Thus there are two disjoint bases \(Z_1,Z_2\) of \(K|U\). If \(U\ne V\),
maximality gives \(\phi(V)<\phi(U)\), so
\[
       |V-U|<2\bigl(r_K(V)-r_K(U)\bigr)\le 2r.
\]
If \(U=V\), then \(|V-U|=0<2r\) as well.
Consequently \(T=D-U\) has size at most \(2r+(2r-1)\).

Projecting any sequence to \(T\) and erasing empty steps works by the
contraction rank formula. A state \((X,D-X)\) with both sides spanning
\(K\) projects to \((X\cap T,T-X)\), and
\(r_{K/U}(X\cap T)=r_K(X\cup U)-r_K(U)=r(K)-r_K(U)\).
For the converse put \(Z_1\) on the first side and \(Z_2\) on the
second by moving just the misplaced labels, one at a
time. Both original bases in \(W\) remain in place. Execute the
sequence on \(T\) and move all of \(U-(Z_1+Z_2)\) singly. Throughout,
each side contains a basis of \(K|U\) and a spanning set of \(K/U\),
so it spans \(K\). The two bases in \(W\) have now switched sides. They allow us
to finish by moving the still unused labels of \(Z_1+Z_2\) singly.
Rank zero needs only single moves.
\end{proof}

\begin{proof}[Proof of \thref{th:small} and completion of \thref{th:equiv}]
Choose \(S_0\) by \eqref{eq:small}. If the pair has a reversal, erase
all labels outside \(S_0\) from its steps and discard the empty steps.
The two parts on \(S_0\) span \(\cut{S_0}\) at every time by
\eqref{eq:contract}. This is a transfer sequence.

Conversely, take a transfer sequence on \(S_0\). Use
\leref{le:enlarge} with \(T=S_0\), and take \(F=\varnothing\).
By \eqref{eq:small} the \(3d\) case of \leref{le:spares} applies. So
the transfer sequence is a plan on \(S_0\) that extends to a plan on
\(S\). Proposition~\ref{pr:realize} turns the plan on \(S\) into a
reversal. This proves the equivalence for \(S_0\).

For \(T\), apply \leref{le:linear} to
\(K=\cut{S_0}\) with parts \(A\cap S_0,B\cap S_0\). Since \(r(K)\le d\),
the set \(T\) has size at most \(4d-1\). Successive contractions give
\(K/(S_0-T)=\cut T\). If \(g^*(M)>3d\), then \(S_0=\varnothing\), and
the empty sequence serves for both sets.

Finally, the failing-minor argument after \thref{th:small} gives the
implication from \textup{(i)} to \textup{(ii)} in \thref{th:equiv}:
under \textup{(i)} the two chosen bases have a reversal.
\prref{pr:lift} gives the converse implication.
\end{proof}

\paragraph{Finding the small set.}
A rank query returns \(r_M(X)\) for a specified set \(X\).
Under the hypotheses of \thref{th:small}, \(O_d(n^{3d})\) such queries
suffice to decide whether a reversal exists. Start with \(X=E\).
Try all sets \(Y\subseteq X\) of size at most \(3d\) until one satisfies
\(r_M(X-Y)<r_M(X)\). Replace \(X\) by \(X-Y\) and repeat.
There are at most \(d\) deletions by the rank argument in
\refsection{sec:prepare}. At termination \(S_0=E-X\) satisfies
\eqref{eq:small}. Otherwise a cocircuit \(D\) would give a further
deletion \(Y=D\cap X\). Indeed \(Y\) has at most \(3d\) elements, and
\(X-Y\) lies in \(\cl_M(X)-D\), a proper subflat of \(\cl_M(X)\)
because \(X\) meets \(D\).
The proof above uses only \eqref{eq:small} about \(S_0\).
Compute the rank table of \(\cut{S_0}\) by \eqref{eq:contract}, using
a number of queries that depends only on \(d\).
Use this table to find the two bases and the maximizing set in
\leref{le:linear}, breaking ties by largest cardinality. All remaining
work depends only on \(d\). On \(T\) record a state by its subset of
already moved labels. Its two current parts are determined by that subset.
Keep only states in which both parts span. From a reachable state add
one unused label or two unused labels from opposite original parts.
The full set is reachable exactly when a transfer sequence exists.
There are at most \(2^{4d-1}\) states in this last search. This decides
existence under the girth and rank promises. The argument for the long
orders in \(M\) is existential.

\section{Prescribing the last elements}\label{sec:end}

Throughout this section, \(M\) has rank \(n\) and ground set
\(E=A\dd B\) with \(A,B\) bases.

\begin{corollary}\label{cor:last}
Fix positive integers \(d,s\). For all sufficiently large \(n\),
suppose \(g(M)\ge n-d+1\) and \(g^*(M)>5d+2s\). Any ordered list
of \(s\) distinct elements of \(A\) can be the last \(s\) elements of
\(A\) in a reversal. In fact, any legal sequence of \(s\) swaps from
\((B,A)\) using distinct labels can be the reverse of the final \(s\)
swaps.
\end{corollary}

\begin{proof}
First suppose that the \(s\) swaps from \((B,A)\) are given. Let
\(T\) be the set of \(2s\) labels they use, and \(F_A,F_B\) its parts
in \(A,B\). After these swaps the state is precisely the target
\eqref{eq:target}. Since \(g^*(M)>5d+2s\), no cocircuit lies in \(T\)
and every cocircuit has more than \(5d\) elements outside \(T\).
Thus \(E-T\) spans \(M\), \(\cut T\) has rank zero, and keeping all
of \(T\) fixed gives an empty plan on \(T\). Apply
Lemmas~\ref{le:enlarge} and \ref{le:spares}, then \prref{pr:realize}.
They give legal symmetric exchanges from \((A,B)\) to the target that
leave \(T\) fixed. Append the given swaps in reverse.

To obtain the given list, start from \((B,A)\) and take its elements
in reverse order. We construct \(s\) legal swaps that use these
elements in that order. At a step with prescribed unused element
\(x\), let \(D\) be its current basis and \(C\) the opposite basis.
The cocircuit \(E-\cl_M(D-x)\) contains \(x\) and meets \(C\), so
it supplies at least \(g^*(M)-1\) partners \(y\in C\) for which
\(D-x+y\) is a basis. At most \(s-1\) of those have already moved
and at most \(d\) fail the test on \(C\). Since \(g^*(M)>5d+2s\), a
legal unused partner remains. This constructs the required backward
sequence.
\end{proof}

For example, when \(s=2\) the corollary lets us move any prescribed
\(n-2\) elements of \(A\) first. We may also choose the order of the
last two.

\paragraph{Scope.}
The bound on \(|S|\) in \eqref{eq:scales} uses that \(d\) is fixed.
The unrestricted conjecture remains open. How small can the rank
threshold \(n_0(d)\) in \thref{th:equiv} be taken?

\clearpage
\begingroup
\linespread{1.05}\normalsize
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}